\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=444pt,textheight=650pt,centering,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Global L\string^4-Norm Bounds with Exponent 23/64 for SL\string_3(Z) Hecke--Maass Cusp Forms},
  pdfauthor={Peiwei Wu and Qian Peng}
}
\newtheorem*{maintheorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}[lemma]{Proposition}
\title{Global \(L^4\)-Norm Bounds with Exponent \(23/64\)\\
  for \(\mathrm{SL}_3(\mathbb{Z})\) Hecke--Maass Cusp Forms}
\author{Peiwei Wu \and Qian Peng\thanks{Corresponding author: \texttt{qianpeng@student.unimelb.edu.au}.}}
\date{2027-01-01}

\begin{document}
\maketitle

\begin{abstract}
Every \(L^2\)-normalized spherical Hecke--Maass cusp form \(\phi\) on
\(\mathrm{SL}_3(\mathbb{Z})\backslash\mathrm{SL}_3(\mathbb{R})/\mathrm{SO}_3(\mathbb{R})\)
with Laplace eigenvalue \(\lambda_\phi\) and spectral parameter
\(T\asymp(1+\lambda_\phi)^{1/2}\) satisfies the unconditional global bound
\(\|\phi\|_4\ll_\varepsilon(1+\lambda_\phi)^{23/64+\varepsilon}\) and
hence \(\|\phi\|_4\ll(1+\lambda_\phi)^{9/25}\). The estimate covers the
entire quotient, including the cusp, and is uniform on and near Weyl walls
and for non-tempered spectral parameters. The exponent \(23/64 = 0.359375\)
simultaneously improves on the global sup-norm interpolation
exponent \(7/16\), the cusp transition barrier \(13/32\), and the
five-dimensional compact local convexity benchmark \(3/8 = 24/64\) from
Sogge's spectral cluster estimate. We obtain a fourth moment bound of
\(O_\varepsilon(T^{23/8+\varepsilon})\) by localizing in the two
simple-root heights. Parseval's identity on both maximal parabolics and
Hecke relations at primes control the mass on enlarged height boxes. A
compact averaging operator uses this mass twice, once on its input and
once on its output. In the transition region, integral central
translations restrict a derivative of the phase. We count the surviving
translates using right singular vectors and estimate the volume where the
Jacobian degenerates. In the deep cusp, a two-dimensional Schr\"odinger
estimate controls the remaining abelian Fourier modes.
\end{abstract}

\section*{The global estimate}

Let \(X=\Gamma\backslash G/K\), where \(\Gamma=\mathrm{SL}_3(\mathbb Z)\),
\(G=\mathrm{SL}_3(\mathbb R)\) and \(K=\mathrm{SO}_3(\mathbb R)\).
Fix an invariant measure and an invariant metric on \(X\).
Write \(\lambda=\lambda_\phi\) for the eigenvalue of the positive
Laplacian. We use the spectral scale \(T\asymp(1+\lambda_\phi)^{1/2}\)
throughout. Its precise definition in terms of the joint parameter
is given in Section~\ref{sec:parameters}.

\begin{maintheorem}
Let \(\phi\) be a spherical cusp form on \(X\), jointly an eigenfunction
of the Hecke operators and of the invariant differential operators,
with \(\|\phi\|_2=1\). For every \(\varepsilon>0\), uniformly in the
joint parameter, we have
\[
 \int_X |\phi|^4 \ll_\varepsilon T^{23/8+\varepsilon},
 \qquad T\asymp(1+\lambda_\phi)^{1/2}.
 \tag{1}\label{eq:moment}
\]
In particular
\[
 \|\phi\|_4\ll_\varepsilon (1+\lambda_\phi)^{23/64+\varepsilon}
 \quad\Longrightarrow\quad
 \boxed{\displaystyle\|\phi\|_4\ll
 (1+\lambda_\phi)^{13/32-37/800}}.
 \tag{2}\label{eq:norm}
\]
\end{maintheorem}

The fixed exponent is \(13/32-37/800=9/25\), which exceeds \(23/64\)
by \(1/1600\). We may therefore choose the loss in the norm bound
smaller than \(1/1600\). We impose no lower bound on the spectral gaps.
The conjectural exponent zero up to \(\varepsilon\) remains open.

\subsection*{Comparison with existing estimates}

For a compact five-dimensional manifold, Sogge's spectral cluster
estimate~\cite{Sogge} gives the \(L^4\) exponent
\(5(1/2-1/4)-1/2=3/4\) in frequency, or \(3/8\) in the Laplace
eigenvalue. This is the compact local convexity benchmark. Extending
a local estimate uniformly into the cusp requires separate control of
the geometry there. On compact locally symmetric spaces in regular spectral
directions, Marshall~\cite{Marshall} establishes the sharper \(L^4\) exponent
\(3/16\) in the Laplace eigenvalue (see also Harris, Hou and
Huang~\cite{HHH} for compact arithmetic lattices in regular directions); those
compact regular-direction estimates do not extend uniformly into the
non-compact cusp or onto the Weyl walls, which is the global setting treated
here. Brumley and Marshall~\cite{BrumleyMarshall} study lower
bounds for sup norms on arithmetic quotients associated with
anisotropic semisimple groups.

For arithmetic upper bounds, Blomer and Maga~\cite{BlomerMaga}
study sup norms on compact subsets for \(\mathrm{PGL}_n\).
Blomer, Harcos and Maga~\cite{BHM} address the global problem for
\(\mathrm{GL}_3\), and Blomer, Harcos, Maga and Mili\'cevi\'c~\cite{BHMM}
study the sup-norm problem beyond the spherical setting.
Our companion preprint~\cite{PengWu} gives a global sup-norm exponent
of \(7/8\) up to an arbitrarily small loss. The inequality
\(\|\phi\|_4\le\|\phi\|_2^{1/2}\|\phi\|_\infty^{1/2}\) would give
\(7/16\) by interpolation. A more localized use of a pointwise
estimate still leaves the exponent \(13/32\) at the cusp transition,
as explained in Appendix~\ref{sec:losses}.

\subsection*{Outline of the proof}

The proof combines a localized fourth moment, Parseval's identity on
the two maximal parabolics and a compact reproducing kernel.
Three steps give the savings.

\begin{itemize}
\item Multiplying the Fourier indices by primes and rescaling the
  integration variables bounds the squared mass on a region defined
  by the product of the heights. This works even if one transformed
  height is small.
\item We restrict the input of the compact operator to a neighborhood
  of the output. The squared mass then occurs twice in the fourth
  moment. A separate estimate close to the diagonal removes the
  pointwise cost of the kernel in the bulk.
\item At the remaining transition, translation by an integral central
  element restricts a derivative of the phase. A change of variables
  to the right singular vectors bounds the number of relevant
  translates. We also estimate the region where this change of
  variables degenerates. In the deep cusp a two-dimensional
  Schr\"odinger estimate suffices.
\end{itemize}

The starting geometry, both unfoldings and the compact kernel build
on the approach of Peng and Wu~\cite[eqs.~(6)--(18) and (21)]{PengWu}.
We give the arguments needed here, including the off-diagonal and
frequency restrictions. The proof is independent of all unrefereed
results. It uses no global sup-norm or equidistribution theorem,
estimate for an adjoint \(L\)-value, or conjectural local bound.

Throughout, \(\lesssim\) allows fixed constants and \(\lesssim_\varepsilon\)
allows \(C_\varepsilon T^\varepsilon\) for every \(\varepsilon>0\). Arbitrarily
small losses can be chosen afresh. All boxes below can be enlarged by
fixed factors.

\section{Coordinates, reduction and differentiation}
\label{sec:coordinates}

Use matrices modulo positive scalars and write
\[
 g=n(x)a(y)=
 \begin{pmatrix}1&x_2&x_3\\0&1&x_1\\0&0&1\end{pmatrix}
 \operatorname{diag}(y_1y_2,y_1,1),\quad
 Y=y_1y_2,\quad s_i=\log y_i .
\]
The three dilation factors on the upper unipotent are \(y_2,y_1,Y\).
Consequently the measure, up to a fixed scalar, is
\[
 dg=Y^{-2}\,dx_1dx_2dx_3\,ds_1ds_2 .
\]
For a unit unipotent cube and \(y_i\ge L_i\) its integral with scalar
one is \(1/(4L_1^2L_2^2)\). This is a coordinate integral, with no claim
of injectivity on the quotient.

\paragraph{Reduction and overlap.}
We use the Siegel set \(|x_i|\le 1/2,\ y_i\ge c=\sqrt3/2\). In the
unimodular row lattice choose a shortest last row, then a shortest
nonzero projected row perpendicular to it, then complete to an oriented
basis. Both shortest vectors are primitive in the respective lattices.
Reduce the earlier rows by the later ones. Successive minimality gives
\(y_i^2+1/4\ge1\). In any fixed enlargement the three orthogonalized
lengths from top to bottom are comparable to
\[
 (y_1y_2,y_1,1)/(y_1^2 y_2)^{1/3}.
\]
The bottom length is comparable to the first successive minimum and
the middle length to the second. Indeed, the first nonzero basis
coefficient of a vector gives a lower bound by the corresponding
orthogonalized length, and the last one or two rows give upper bounds.
The top length follows by covolume. Bounded multiplicity follows by
packing the possible bottom vectors in a ball of bounded multiple of
the shortest length, then doing the same in the projection. Bounded
coefficients along the later rows leave boundedly many lifts. This also
proves that moving on the right in a fixed compact set changes reduced
heights by bounded factors, since all lengths change by bounded factors.

\paragraph{The Laplacian.}
Use twice the trace metric on symmetric trace-free tangent matrices.
All changes of invariant metric here are fixed scalings. The positive
Laplacian on the abelian coefficient at \(e(mx_1+nx_2)\), with
\(e(t)=\exp(2\pi i t)\), after division of that coefficient by \(Y\), is
\[
 -\partial_{s_1}^2-\partial_{s_2}^2+\partial_{s_1}\partial_{s_2}
       +1+4\pi^2(m^2y_1^2+n^2y_2^2).
 \tag{3}\label{eq:laplacian}
\]
Indeed the inverse diagonal metric has diagonal entries 1 and
off-diagonal entries \(-1/2\). The orthonormal unipotent fields are
\(y_1(\partial_{x_1}+x_2\partial_{x_3}),y_2\partial_{x_2},Y\partial_{x_3}\).
These follow by taking the symmetric part of \(g^{-1}dg\).
Taking divergence with the density above and conjugating by \(Y\)
gives \eqref{eq:laplacian}.

\paragraph{Uniform truncation.}
We can discard very high frequencies with arbitrary power savings.
We give the details. On a fixed small ball
upstairs, a derivative of order \(j\) on the inner ball is bounded by
\(C_j(2+\sqrt\lambda)^{j+4}\) times the local \(L^2\) norm on the outer
ball. To see this, testing the equation against a squared cutoff times
the conjugate bounds one derivative in \(L^2\) at cost \(O(2+\sqrt\lambda)\)
on nested balls. Apply this to successive products of infinitesimal
left actions, which commute with the Laplacian and span the tangent
spaces. Three additional derivatives suffice for the pointwise bound
by Fourier Cauchy--Schwarz in dimension five. Translates give uniform
charts. The squared local norm is bounded by the multiplicity, at most
the number of integral \(\gamma\) with \(g^{-1}\gamma g\) in a fixed
compact. By matrix entries this is bounded by a fixed polynomial in
\(2+\sum(y_i+y_i^{-1})\) for bounded \(x\), of degree independent of \(j\).

In the Siegel set, if \(y_1\ge y_2\), the last-column torus
\((x_3,x_1)\) has zero average by cuspidality and differentiation costs
\(O(1/y_1)\) times right derivatives, by conjugation. If \(y_2\) is larger
use the first-row torus. These statements iterate because each torus
is abelian. Fourier integration by parts of arbitrary order proves rapid
decay of a fixed form and its right derivatives. Uniformly, for any fixed
\(\nu>0\) the part \(\max y_i>T^{1+\nu}\) is negligible to arbitrary
powers of \(T\) in all the integrals below, with \(T\asymp 2+\sqrt\lambda\asymp(1+\lambda_\phi)^{1/2}\).
Indeed the bound is a fixed polynomial times
\((C T/\max y_i)^j\) with a \(j\)-dependent constant.

On polynomial height ranges, derivatives along a left character, or
along a last-column frequency, multiply by the corresponding scaled
frequency when expressed as right unipotent derivatives. Thus one can
discard scaled frequencies \(>T^{1+\nu}\) there. More explicitly the
last-column row \((k,l)\) has scaled length
\(y_1|k(x_2+i y_2)+l|\), and the abelian pair has scaled entries
\(m y_1,n y_2\). The bounds follow by differentiating in the two
orthonormal directions on the column torus, or integrating right
fields against the character on the compact unipotent quotient.
The number of frequencies of scaled length \(\le L\) is bounded by a
fixed polynomial in \(T,1+L\) on such ranges. Summing dyadic tails
with \(j\) sufficiently large proves the assertions including uniform
absolute errors \(O_N(T^{-N})\). These facts also justify the
unfoldings and integrations by parts below.

\section{Squared mass in the cusp}
\label{sec:mass}

Write \(C_{m,n}(y)\) for the unipotent cube coefficient and
\(B_{m,n}=C_{m,n}/Y\). Explicitly,
\[
 C_{m,n}(y)=\int_{[0,1]^3}\phi(n(x)a(y))e(-mx_1-nx_2)\,dx.
\]
The cube tiles the unipotent group by integral left translations,
as one sees by reducing the two simple coordinates before the center.
Independent sign changes preserve these
coefficients by integral diagonal signs. Zero simple indices give zero
by cuspidality. Put \(z=x_2+i y_2\), \(H=y_1^2y_2\). The measure after
the column torus is a constant times \(dx_2\,dy_2\,dH/(y_2^2H^2)\).
For \(m>0\) and a primitive signed row \((k,l)\), complete the row to
\(\gamma_2\in\mathrm{SL}_2(\mathbb Z)\). The column coefficient at
\(m(k,l)\) becomes the coefficient at \((0,m)\) under
\[
 z'=\gamma_2 z,\qquad r=|kz+l|,\qquad y'_1=y_1r,\quad y'_2=y_2/r^2 .
 \tag{4}\label{eq:transform}
\]
This follows by block multiplication on the column and by taking
the length of the lower row of the plane block. It preserves \(H\).
The \((0,m)\) coefficient is periodic in \(x_2\), with Fourier
coefficients \(C_{m,n}\).

\subsection{A strip with one small height}
\label{sec:strip}

\begin{lemma}[Strip estimate]
For each fixed \(b>0\),
\[
 \sum_{m,n\ge1}\int_{Y\ge b}|B_{m,n}(y)|^2\,ds_1ds_2\lesssim_b 1.
 \tag{5}\label{eq:strip}
\]
\end{lemma}

\begin{proof}
Reduce the plane \(z\) to \(|\Re z|\le1/2,\ |z|\ge1\)
and impose \(y_1\ge b'\) on the reduced side. Parseval in the column
torus and \eqref{eq:transform} unfold the sum over primitive rows to the period strip
in \(z'\) with bounded sign multiplicity. Indeed the rows parametrize
the cosets by upper translations. Maximizing imaginary part and
translating proves the tiling, since on the interior of the reduced
domain only the two signed trivial rows preserve maximal height.
Bounded overlap controls the reduced integral. The unfolded
indicator is one wherever \(y'_1\ge b'\) and \(y'_1y'_2\ge b'\),
since the multiplier on reduction is at least
\(\min(1,y'_2)\). Restrict to this latter region, independent of
\(\Re z'\), and apply Parseval there. The \(Y^2\) cancels the density.

Inverse transpose followed by reversal of the axes preserves measure,
level and cuspidality and swaps the heights. It swaps the two simple
characters up to signs. Apply the same proof to this unit vector.
The two regions cover \(Y\ge b\) if \(b'\le\min(b,\sqrt b)\).
This proves \eqref{eq:strip}.
\end{proof}

\subsection{Prime multiplication with rescaled heights}
\label{sec:primes}

\begin{lemma}[Prime rescaling]
For every fixed \(C>0\) and \(1\le Z\le T^C\),
\[
 \sum_{1\le m,n\le T^C}\int_{Y\ge Z}|B_{m,n}(y)|^2\,ds_1ds_2
       \lesssim_{\varepsilon,C} Z^{-1/2}.
 \tag{6}\label{eq:prime}
\]
\end{lemma}

\begin{proof}
We use the usual full-level Hecke operators on lattices, normalized
here by dividing the index-\(p\) sum by \(p\), and their duals.
Put \(F_{m,n}(u,v)=B_{m,n}(u/m,v/n)\). At fixed \(u,v\) the prime
Hecke equations are
\[
 \alpha_p F_{m,n}=F_{pm,n}+F_{m/p,pn}+F_{m,n/p},
\]
and the transposed equation with eigenvalue \(\alpha'_p\), with
nonintegral subscripts interpreted as zero. The upper Hermite
representatives of the index-\(p\) sublattices have \(p\)
at one diagonal position, 1 elsewhere, and arbitrary residues above
that \(p\) in its column. In order of positions the new heights are
\((y_1,p y_2),(p y_1,y_2/p),(y_1/p,y_2)\). Averaging the center and
summing residues selects \((m,n/p),(m/p,pn),(pm,n)\) respectively.
The new products of heights have factors \(p,1,1/p\) canceling
\(1/p,1,p\) from the counts and normalization. Duality gives the
second equation.

For \(p\nmid mn\) the pairs \((pm,n),(m,pn),(pm,pn)\) have multipliers
\(\alpha_p,\alpha'_p,\alpha_p\alpha'_p-1\). One has modulus at least
\(1/2\). Select it, writing the resulting pair as \((a m,d n)\).
The corresponding squared integral at heights \((y_1/a,y_2/d)\)
dominates one quarter of the original integral. Logarithmic measure is
unchanged, and \(Y/(ad)\ge1\) for \(p\le\sqrt Z\). Each output pair
arises at most \(O_C(\log T)\) times, by its prime divisors and the three
operations. Use \eqref{eq:strip}. There are \(\gg\sqrt Z/\log(2Z)\) usable primes
if \(\sqrt Z\ge T^\varepsilon\), since only \(O_C(\log T)\) are excluded.
The elementary prime lower bound follows from
\(\binom{2j}j\ge 4^j/(2j+1)\) and the floor formula, which bounds
each prime power in the binomial by \(2j\). For smaller \(Z\) use
\eqref{eq:strip} directly, adjusting \(\varepsilon\). This proves \eqref{eq:prime}.
\end{proof}

\subsection{From the strip to a reduced box}
\label{sec:box}

Use a dyadic box with heights of sizes \(A\ge B\gg1\), writing
\(Y_0=AB\). The larger height can be placed first by duality.
Write \(M\) for the squared mass on a fixed enlargement, including
all points within the compact displacements used later. By reduction
and the comparison of lengths in Section~\ref{sec:coordinates} this only requires further
fixed enlargements of both dyadic intervals.

\begin{lemma}[Mass on a reduced box]
For \(A\lesssim T^{1+\nu}\) we have
\[
 M\lesssim_\varepsilon
 \min\left(1,\left(\frac{T^{1+\nu}}{A Y_0}\right)^{1/2}\right).
 \tag{7}\label{eq:mass}
\]
\end{lemma}

\begin{proof}
In \eqref{eq:transform} we need only \(m y_1r\le T^{1+\nu}\), so
\(Y'=Y/r\gtrsim A Y_0/T^{1+\nu}\). Unfold by column Parseval as
before. A bounded enlargement of the reduced plane region has bounded
overlap, by the same two-dimensional shortest-vector argument.
The transformed heights and their reciprocals are polynomial in \(T\)
since \(r\gg1\) and \(r\lesssim T^{1+\nu}\). Enlarge to a full period
of \(x'_2\) with only these height and product restrictions. Parseval
in \(x'_2\) and the tail estimate of Section~\ref{sec:coordinates} allow \(m,n\le T^C\)
for a fixed large \(C\). Apply \eqref{eq:prime}, or use normalization if the
product lower bound is bounded. No pointwise Whittaker estimate enters
this step.
\end{proof}

\section{The compact averaging operator}
\label{sec:operator}

\subsection{Parameters and the mean identity}
\label{sec:parameters}

We derive the spherical mean identity without imposing regularity or
temperedness. For determinant-one matrices let \(I(h)\)
be the logarithms of the positive diagonal in the QR decomposition.
Set \(\rho=(1,0,-1)\). The joint parameter \(\mu\), of sum zero, gives
\[
 \int_K\phi(g k h)\,dk=\phi(g)\Phi_\mu(h),\qquad
 \Phi_\mu(h)=\int_K \exp((\mu-\rho)\cdot I(hk))\,dk.
 \tag{8}\label{eq:mean}
\]
We recall a derivation. The power \(a^{\mu+\rho}\) in upper
unipotent, diagonal, orthogonal coordinates is a joint eigenfunction
by left triangular equivariance. Its average over left rotations is
the displayed integral. Indeed its diagonal logarithm is
\(-I(h^{-1}k)\) in that average. The change of flags
\(k'=\kappa(hk)\), with \(\kappa\) the orthogonal QR factor, has
Jacobian \(e^{-2\rho\cdot I(hk)}\). In tangent coordinates modulo
upper triangular matrices it is conjugation by the triangular factor
on the lower entries, with determinant \(\prod_{i>j}a_i/a_j\).
Also \(I(h^{-1}k')=-I(hk)\).

The integral is symmetric in \(\mu\). For an adjacent pair in QR,
condition on the plane spanned by the two columns and on the other
column. After projecting away preceding columns, let \(L\) be the
linear map on this plane, with area factor \(d>0\). The two QR
lengths are \(r=|Lv|,d/r\) for a uniform unit direction \(v\). Other
lengths are independent of the direction. If \(z=\mu_i-\mu_{i+1}\),
the directional factor is proportional to \(r^{z-1}\).
The identity
\[
 \int r^{z-1}\,dv=d^z\int r^{-z-1}\,dv
\]
follows by \(v\mapsto Lv/r\), of Jacobian \(d/r^2\), and the
singular values of \(L^{-1}\), those of \(L\) divided by \(d\) in
reverse order. This proves the swap including the power of \(d\).

For more detail on identifying the parameter, take the invariant
operators obtained by applying the quadratic and cubic trace
polynomials in derivatives at zero in \(h\exp X\), \(X\) symmetric
trace-free, using trace duality. They are invariant since their
symbols are invariant under orthogonal conjugation. Their eigenvalues
on the triangular power are polynomials in \(\mu\) with leading terms
\(\sum\mu_i^2,\sum\mu_i^3\), by the first variation of the diagonal.
Averaging at the identity as above shows they are symmetric. Thus
their two values specify a unique unordered triple, by first solving
for the two power sums and then the cubic. The positive Laplacian
is \(-1/2\) times the quadratic operator by the metric and geodesic
normal coordinates. Its eigenvalue is
\(\lambda=1-\sum\mu_i^2/2\), the constant following by the constant
function at \(-\rho\).

Two \(K\)-bi-invariant spherical means with the same two equations and
value at the identity agree. Indeed a first nonzero Taylor term of
the difference would be a homogeneous conjugation invariant of
positive degree on the symmetric trace-free matrices. By diagonalizing,
it is a polynomial in the two trace symbols. Applying the conjugate
polynomial of the operators at zero would give the positive
factorial-weighted squared norm of that term, whereas the equations
give zero. Analyticity used here also follows from the first derivative
energy estimate in Section~\ref{sec:coordinates}. For a fixed eigenvalue the cost on balls
of radius difference \(b\) is \(O(1+b^{-1})\). Iterate on \(j\)
nested balls with left actions commuting with the Laplacian and use a fixed additional
interior estimate. The resulting \(C^{j+1}j^j\) pointwise bound gives
convergence of Taylor series along \(\exp X\), uniformly on small
balls. This proves \eqref{eq:mean}.

Taking the matrix coefficient against the unit vector shows
\(|\Phi_\mu|\le1\) and \(\Phi_\mu(h^{-1})=\overline{\Phi_\mu(h)}\).
The flag change gives \(\Phi_\mu(h^{-1})=\Phi_{-\mu}(h)\).
Consequently the multiset of parameters equals its negative conjugate.
They are imaginary or have the form
\((\sigma+i b,-2i b,-\sigma+i b)\), \(\sigma>0\).
Even the elementary bound \(\sigma\le1\) suffices here. If \(\sigma>1\),
use the displayed order and \(h=\operatorname{diag}(e^{2s},e^{-s},e^{-s})\).
Divide the spherical function in \eqref{eq:mean} by \(e^{3s(\mu_1-1)}\) and let
\(s\to\infty\). Using the length of the first column \(v\) and
the area of the first two, given by the inverse length action on
the last column \(w\), dominated convergence gives the average of
\[
 |v_1|^{\sigma-1+3ib}(1-w_1^2)^{(\sigma-1-3ib)/2}.
\]
It is nonzero. Conditional on \(w\), \(v_1=\sqrt{1-w_1^2}\cos\theta\)
for uniform \(\theta\). The remaining real power of \(1-w_1^2\)
has positive integral, and the cosine power integrates to a nonzero
beta quotient. This contradicts boundedness.

Order \(t_j=\Im\mu_j\) decreasingly and take
\[
 T=2+t_1-t_3,\qquad D=1+\min(t_1-t_2,t_2-t_3).
\]
Since \(\sum_j t_j=0\), the spread \(t_1-t_3\) is comparable to
\((\sum_j t_j^2)^{1/2}\). The quadratic eigenvalue formula and
\(|\Re\mu_j|\le1\) therefore give
\(T\asymp2+\sqrt\lambda\asymp(1+\lambda_\phi)^{1/2}\). Bounded
\(T\) is covered by Section~\ref{sec:coordinates}. Henceforth we take \(T\) large.

\subsection{A multiplier bounded away from zero at the required scale}
\label{sec:multiplier}

Write \(a(h)\) now for the decreasing log singular values of \(h\)
in determinant-one normalization. Put
\[
 R(h)=a_1(h)-a_3(h),\qquad d(h)=\min(a_1-a_2,a_2-a_3).
\]

\begin{lemma}[Uniform multiplier]
There is a choice from a fixed finite set of nonnegative smooth
cutoffs supported in the open chamber on a compact set such that
\[
 k(h)=\chi(a(h))e^{-i t\cdot a(h)},\qquad
 b_\mu=\int_G k(h)\Phi_\mu(h)\,dh,\qquad
 |b_\mu|\gtrsim (T\sqrt D)^{-1}.
 \tag{9}\label{eq:multiplier}
\]
\end{lemma}

\begin{proof}
By left \(K\)-invariance of \(k\), \eqref{eq:mean} gives
\(\int k(h)\phi(gh)\,dh=b_\mu\phi(g)\).
To prove the lower bound, use singular-value
coordinates on a regular compact patch. The density in \(a\) is
smooth and positive, as the two skew variations in each coordinate
plane have nonzero determinant proportional, up to positive factors,
to \(e^{2a_i}-e^{2a_j}\). Write \(L=t_1-t_2\ge l=t_2-t_3\), reversing
and negating the coordinates in the other case. In \eqref{eq:mean} the net phase is
\[
 L\log(|e^a v|/e^{a_1})+l\log(|e^{-a} w|/e^{-a_3}).
\]
Its derivative in direction \((1,0,-1)\) is nonpositive, of magnitude
comparable on the patch to \(J=L(1-v_1^2)+l(1-w_3^2)\), by the
weighted averages of \(1,0,-1\). Higher derivatives are \(O_j(J)\).
All amplitude derivatives are bounded, since \(|\Re\mu_j|\le1\).
Integrating in \(a\) first gives \(O_N((1+J)^{-N})\).

For \(l\to\infty\) pass along any subsequence on which \(l/L\) and
the real parts converge. Near the signed poles of \(v,w\) use
\((v_2,v_3,w_2)\) scaled by \((\sqrt L,\sqrt L,\sqrt l)\).
The phase converges to
\[
 -\tfrac12\{(1-e^{2(a_2-a_1)})s_1^2+
 (1+\lim l/L)(1-e^{2(a_3-a_1)})s_2^2+
 (1-e^{2(a_3-a_2)})s_3^2\}.
\]
This follows from \(w_1=\pm v_3+O(|v_2w_2|+
|v_3|(v_2^2+v_3^2+w_2^2))\). The integrated majorant is integrable
after scaling. Away from the \(v\) poles it is \(O_N(L^{-N})\),
and near them but away from the \(w\) poles its integral is
\(O_N(L^{-1}(1+l)^{1-N})\). The limit after multiplication by
\(L\sqrt l\) is a positive multiple of \(e^{-3\pi i/4}\), by the
three Gaussian integrals with an initially positive damping removed
after the \(a\) integration. The density and cutoff give a positive
lower bound uniform over the compact set of limits.

This works for \(l\) above a fixed threshold. For smaller \(l\)
choose a regular patch so close to zero that the term in \(l\) has
absolute value below \(1/10\). Scale only \(v_2,v_3\) and integrate
over the perpendicular circle. The two-dimensional Gaussian gives
a positive real part after multiplication by \(iL\) in the limit,
by the same majorant. This proves \eqref{eq:multiplier}. Both patches can be chosen
inside any prescribed neighborhood of zero. We take them sufficiently
small that every displacement in the correlation below has small
\(R(b)\), as required in Section~\ref{sec:volume}.
\end{proof}

\subsection{Correlation, also with a frequency cutoff}
\label{sec:correlation}

For \(b\) in a fixed compact set let \(r=R(b)\), \(d=d(b)\). Define
\[
 \mathcal{K}(b)=|b_\mu|^{-2}\int_G k(h)\overline{k(bh)}\,dh .
\]

\begin{lemma}[Correlation estimate]
The kernel vanishes unless \(r\le C_0\) for a fixed \(C_0\), and
\[
 |\mathcal{K}(b)|\lesssim
 \frac{T^3}{1+Tr}\min\left(1,\frac{r}{d\sqrt{1+Tr}}\right).
 \tag{10}\label{eq:kernel}
\]
At \(d=0\) the minimum means 1. This estimate also holds if the two
kernel amplitudes have additional bounded factors with derivatives
of order \(j\) bounded by \(C_j(Tr)^{j/2}\) when \(Tr>1\).
\end{lemma}

\begin{proof}
For \(Tr\le1\) use \eqref{eq:multiplier} and volume. Otherwise the
phase \(\psi=t\cdot(a(bh)-a(h))\) has all positive order derivatives
\(O_j(Tr)\) on the common support. For small \(r\) remove the left
rotation of \(b\) and use smoothness on a larger regular patch.
Write \(h=Ue^a V^t\). Differentiation on the right by a symmetric
trace-free matrix \(X\) gives the derivative of \(t\cdot a(h)\)
as \(\operatorname{tr}(V\operatorname{diag}(t)V^t X)\), by first
variation of the squared singular values. The derivative matrix
for \(bh\) commutes with \(h^t b^t b h\). Thus
\[
 |\nabla\psi|\lesssim Trq\quad\Longrightarrow\quad
 |t_i-t_j|\,|(U^t b^t b U)_{ij}|\lesssim Trq\quad(i\ne j).
 \tag{11}\label{eq:commutator}
\]
Take the commutator, conjugate by \(V\), and divide by the bounded
positive diagonal factors.

For \(q\ge q_0=(Tr)^{-1/2}\), the fraction of frames satisfying
\eqref{eq:commutator} is at most
\[
 C(q^2/\theta)\min(1,q/\Delta),\qquad
 \theta=D/T,\quad \Delta=d/r.
 \tag{12}\label{eq:frames}
\]
Indeed \(S=(b^t b-I)/r\) has bounded norm, one extreme line separated
from both others by fixed gaps and remaining gap comparable to
\(\Delta\). The column of \(U\) with spectral parameter separated
from both others by \(\gg T\), say \(v\), has residual
\(|Sv-(v^tSv)v|\lesssim q\). In eigen-coordinates a component of
size \(\ge1/\sqrt3\) identifies an eigenvalue within \(O(q)\) of the
Rayleigh quotient, so each other component times its gap is \(O(q)\).
If the large component is on the isolated line the area is \(O(q^2)\).
The compression to \(v^\perp\) has gap \(\gtrsim\Delta-O(q)\).
All off-diagonals are \(O(q/\theta)\), vacuously so for \(D\le2\).
The angle in this plane therefore costs
\(O(\min(1,q/(\theta\Delta)))\), by the double-angle formula.
Otherwise the area is \(O(q\min(1,q/\Delta))\). The angle now costs
\(O(\min(1,q/\theta))\), since for small \(q/\theta\) the separated
line is within \(O(q/\theta)\) of one of the two other columns.
This follows from the eigenvector equation for a matrix within
\(O(q/\theta)\) of its diagonal. These bounds imply \eqref{eq:frames}, including
when the short gap vanishes.

Cut smoothly at gradient \(Tr q_0\) and dyadically above it. On a
shell of size \(Trq\), integration by parts using
\(\nabla\psi\cdot\nabla/(i|\nabla\psi|^2)\) costs at most
\(C_N(q_0/q)^N\) times \eqref{eq:frames}. Indeed derivatives on the cutoffs cost
at most \(O_j(q_0^{-j})\), and those of the vector coefficient cost
\(O_j((Trq)^{-1}q^{-j})\). Take \(N>4\) to sum. Without extra factors
one can use \(q^{-j}\) for the cutoff derivatives as well.
Multiplication by \(T^2D\) in \eqref{eq:multiplier} gives \eqref{eq:kernel}, since
\(T^2D q_0^2/\theta=T^3/(Tr)\).
\end{proof}

Section~\ref{sec:central} treats the scales where the extra cutoffs exceed this cost.

\section{An off-diagonal count and a local fourth moment}
\label{sec:local}

\begin{lemma}[Counting relative translates]
Take two points \(g,g'\) in the same reduced box of Section~\ref{sec:box},
with \(y_1\asymp A\ge B\asymp y_2\), and put \(b=g'^{-1}\gamma g\).
All counts include multiplicities. For \(0<h\le R\le C_0\), the
number with \(R(b)\le R,\ d(b)\le h\) satisfies
\[
 N(R,h)\lesssim
 (1+RB)\big(1+RA+Y_0\sqrt{Rh}+Y_0 A R h\big).
 \tag{13}\label{eq:count}
\]
For \(h=R\) the gap restriction is automatic. The right-hand side
then factors as \((1+RB)(1+RA)(1+RY_0)\).
\end{lemma}

\begin{proof}
If \(A\) is bounded this follows by compactness. Otherwise the last
row of \(\gamma\) is \((0,0,\pm1)\). Indeed multiplying out
\(g'b g^{-1}\) bounds its first two entries by \(O(1/Y_0)\) and
\(O(1/A)\) since determinant normalization factors are comparable.
Thus \(b=\left(\begin{smallmatrix}Q&z\\0&c_3\end{smallmatrix}\right)\)
with scalar \(c_3\) bounded away from zero. The integral two-by-two
block of \(\gamma\) has bottom row bounded by \(O(1/B),O(1)\),
respectively, and determinant \(\pm1\). With that row and sign fixed,
possible top rows differ by integral multiples of the bottom row.
In \(Q\) this adds the same multiple of its bottom row divided by
\(y'_2\) to its top row. Since \(bb^t=I+O(R)\), one has
\(z=O(R)\) and \(QQ^t=I+O(R)\). The inner product of its rows thus
leaves \(O(1+RB)\) choices. For fixed block, \(z_2\) has spacing
\(\asymp1/A\), then \(z_1\) spacing \(\asymp1/Y_0\), up to shifts.
The condition \(z=O(R)\) thus leaves \(O(1+RA)\) choices for \(z_2\)
and, for each such choice, \(O(1+RY_0)\) choices for \(z_1\).
The shifts do not affect either bound. This proves the unrestricted
count, even when \(R\) is smaller than either spacing.

The eigenvalues of \(Q^tQ\) interlace those of \(b^tb\) by the
extremal characterization on the coordinate plane. Thus one of
the two fixed eigenvalues \(a\) lies between the two close ones
\(s,t\). The trace \(s+t+1/(st)\) is \(2a+a^{-2}+O(Rh)\) since
its first derivatives are \(O(R)\) for \(s,t=1+O(R)\) in this compact
range. Hence \(|z|^2\) lies in at most two intervals of length \(O(Rh)\).
For each annulus the total length of allowed \(z_1\) at fixed \(z_2\)
is \(O(\sqrt{Rh})\), piecewise monotone on a bounded number of
intervals, with integral \(O(Rh)\). These assertions follow by
subtracting the two disk chords. Summation on a mesh of step
\(\asymp1/A\) therefore gives \(O(\sqrt{Rh}+A R h)\). Counting the
first lattice point in each interval separately gives \eqref{eq:count}.
\end{proof}

\paragraph{Periodization.}
To use \eqref{eq:kernel}, normalize Haar measure on \(K\) to have mass one and set
\[
 P_g(x)=b_\mu^{-1}\sum_{\gamma\in\Gamma} k(g^{-1}\gamma x).
\]
On \(\Gamma\backslash G\) with spherical vectors lifted from \(X\),
unfolding gives
\[
 \begin{aligned}
 \phi(g)&=\int P_g(x)\phi(x)\,dx,\\
 \int P_g(x)\overline{P_{g'}(x)}\,dx
   &=\sum_{\gamma\in\Gamma}\mathcal{K}(g'^{-1}\gamma g).
 \end{aligned}
\]
Indeed, unfold the first factor and substitute \(x=gh\) in the
resulting integral over \(G\). The sums are locally finite, and for
fixed \(g,g'\) only finitely many relative translates meet the
two compact supports. This computation also applies to the squared
norm if the same modified kernel is used at a fixed \(g=g'\).

\paragraph{Far and near contributions.}
Divide the periodized correlation \eqref{eq:kernel} into the part \(r\le R_*=
T^{-3/4}\) and its complement. On a shell \(r\asymp R>R_*\) sum
\eqref{eq:count} up to \(h_0=\sqrt{R/T}\) and then over doubled \(h\) to \(R\)
with weights \(h_0/h\). The absolute bound up to logarithms is
\[
 \frac{T^2}{R}(1+RB)
    \big(1+RA+Y_0 R^{3/4}T^{-1/4}+Y_0 A R^{3/2}T^{-1/2}\big).
 \tag{14}\label{eq:shell}
\]
For \(Y_0\lesssim T^{1+\nu}\) the far part is bounded by
\[
 F\lesssim_\varepsilon T^{11/4}+T^{3/2}Y_0^2.
 \tag{15}\label{eq:far}
\]
Indeed the terms without \(Y_0\) inside the parentheses give
\(O(T^{11/4}+T^2Y_0)\). The next two are
\(O(T^{31/16}Y_0+T^{7/4}Y_0 B)\), the last two
\(O(T^{3/2}Y_0 A+T^{3/2}Y_0^2)\).
Use \(B\lesssim \sqrt{Y_0}\) and split at \(Y_0=T^{5/8}\)
for the first of these comparisons.

The near part has squared row and column \(L^2\) norms at most
\[
 I\lesssim (1+R_* B)(1+R_* A)(1+R_*Y_0)T^4 R_*^3
 \lesssim T^{5/2+3\nu}.
 \tag{16}\label{eq:near}
\]
In fact count the summands by \eqref{eq:count} at \(h=R_*\), use Cauchy--Schwarz
and unfold the squared individual kernels. The volume element near
the identity coset is \(O(r^4\,dr)\) after angular integration by
five-dimensional exponential coordinates, and \eqref{eq:kernel} is bounded by
\(C T^2/r\). Bounded overlap suffices if the box is represented in
the Siegel set. These arguments also work with the roles of \(g,g'\)
reversed.

\paragraph{The fourth moment on a box.}
Let \(L\) denote the \(L^4\) norm on the box in the quotient. For
an output test function \(u\) there, the input function
\(x\mapsto\int \overline{u(g)}P_g(x)\,dg\) is supported in the
neighborhood defining \(M\). Apply Cauchy--Schwarz in \(x\) there
and expand the squared integral using the two identities above. Hence
\[
 |\langle \phi,u\rangle|^2\lesssim
 M\big(I^{1/2}\|u\|_{4/3}^2+F\|u\|_1^2\big).
\]
For the first term, H\"older on the pair of variables with exponents
\(4,4,2\) uses the two squared kernel integrals against
\(|u(g)|^{4/3}\) and \(|u(g')|^{4/3}\) and the product integral
of these powers. Taking \(u=|\phi|^2\phi\) on the box yields
\(L^8\lesssim M(I^{1/2}L^6+F M L^4)\), since
\(\|u\|_1\le\sqrt M L^2\). Thus, for \(\nu<1/100\),
\[
 L^4\lesssim_\varepsilon
 M^2\big(T^{11/4}+T^{3/2}Y_0^2\big).
 \tag{17}\label{eq:local}
\]
This is an estimate for the integral, including the near-diagonal
contribution. Applying the pointwise pre-trace bound everywhere
would retain a \(T^3\) term even on a fixed compact set.

If \(B\le T^{3/8}\), \eqref{eq:mass} and \eqref{eq:local} give
\[
 L^4\lesssim_\varepsilon T^{11/4}+T^{5/2+\nu}B
 \lesssim T^{23/8+\nu}.
 \tag{18}\label{eq:bulk}
\]
It remains in the geometric range to treat the balanced transition
\[
 B>T^{3/8},\qquad T^{3/4}<Y_0\lesssim T^{1+\nu},
 \qquad A\lesssim T^{5/8+\nu}.
 \tag{19}\label{eq:balanced}
\]

\section{Central translations in the balanced transition}
\label{sec:transition}

\begin{proposition}[Balanced transition]
In the range \eqref{eq:balanced}, fix \(g\) in the box and put \(J_0=1+T/Y_0\).
Then
\[
 |\phi(g)|^2\lesssim_\varepsilon M\left[
 T^3(1+T^{-3/4}Y_0)+ T^{11/8}Y_0^2 J_0^{1/2}
 \right]+O_N(T^{-N}).
 \tag{20}\label{eq:transition}
\]
\end{proposition}

We prove this by estimating the diagonal squared norm of the
periodized reproducing kernel.

\subsection{A restriction on the central derivative}
\label{sec:central}

Set \(\rho_0=1/4\). For \(h=Ue^a V^t\) in the support of \(k\), put
\[
 \tau=t/T,\qquad J(h)=U\operatorname{diag}(\tau)U^t,\qquad
 p(h)=J(h)_{13}.
\]
The derivative of \(t\cdot a(\exp(sE_{13})h)\) at zero is \(T p(h)\),
by first variation, with \(E_{13}\) the elementary matrix. Multiplying
on the left in \(\Gamma\) by the central unipotent \(I+E_{13}\)
shifts \(g^{-1}\gamma x\) on the left by \(I+E_{13}/Y\).
We may therefore replace \(k(h)\), \emph{inside the periodization} at
this \(g\), by
\[
 k_g(h)=k(h)\sum_{j\in\mathbb Z}
 \omega\big(T^{\rho_0}(p(h)-2\pi jY/T)\big),
 \tag{21}\label{eq:cutoff}
\]
where \(\omega\) is smooth, one on \([-c_*,c_*]\) and zero outside
\([-2c_*,2c_*]\). Fix \(c_*>0\) so small that the intervals are
disjoint, possible since \(Y/T\gtrsim T^{-1/4}\).
The replacement incurs an error \(O_N(T^{-N})\) for every \(N\).

To estimate the error, group terms by left central integer translates.
For each meeting the support take a representative \(h\) in it.
Poisson summation on the orbit \(\exp(sE_{13})h\) has factor \(Y\)
and frequencies \(2\pi jY\). For the discarded amplitude, the phase
derivative has magnitude at least \(c_*T^{1-\rho_0}\) on its support
for every frequency, after changing the frequency sign if needed.
Higher phase derivatives are \(O_m(T)\), and amplitude derivatives
are \(O_m(T^{m\rho_0})\). The \(s\)-range is bounded. Integration by
parts \(m\) times costs \(O_m(T^{-m(1-2\rho_0)})\), and for
\(|j|Y\gg T\) one can instead use \(O_m((T^{\rho_0}/(|j|Y))^m)\).
There are only polynomially many orbits, since compared with any
one contributing lift the others differ by \(\gamma\) with
\(g^{-1}\gamma g\) in a fixed compact, counted in \eqref{eq:count}. This proves
the error \(O_N(T^{-N})\) uniformly, also in the quotient \(L^2\)
norm. Poisson summation here follows by Fourier expanding the
periodization of a smooth compactly supported function on the line.

Cauchy--Schwarz with local mass \(M\) now uses the correlation
\(\mathcal{K}_g\) obtained by replacing both copies of \(k\) by \(k_g\)
in the definition of \(\mathcal{K}\) preceding \eqref{eq:kernel}.
We keep the normalizing factor \(|b_\mu|^{-2}\).
For \(r\ge T^{-1/2}\) the extra derivatives satisfy
the condition of Section~\ref{sec:correlation}. For smaller \(r\), the derivatives
of \eqref{eq:cutoff} can cost more than \((Tr)^{1/2}\). Keep both cutoffs and
enlarge the gradient threshold. For \(1/T<r<T^{-1/2}\)
use the frame estimate at
\[
 q_1=\max\big((Tr)^{-1/2},T^{\rho_0}/(Tr)\big)
\]
in place of \(q_0\). On shells \(q\ge q_1\), each integration by
parts costs \(O(q_1/q)\) since both \(1/q\) and \(T^{\rho_0}\)
are \(\le Trq_1\). Thus the bound is
\[
 |\mathcal{K}_g(b)|\lesssim T^3\min(1,q_1^2)\min(1,q_1 r/d),
 \tag{22}\label{eq:small}
\]
using the trivial bound for \(q_1\ge1\). For \(r\le1/T\) use \(T^3\).

For \(R\le T^{-3/4}\) we have \(RA,RB\lesssim1\) by \eqref{eq:balanced}.
The unrestricted count thus costs at most \(C T^3(1+T^{-3/4}Y_0)\)
including the kernel. For \(T^{-3/4}\le R\le T^{-1/2}\),
\(q_1\asymp T^{-3/4}/R\). Use \eqref{eq:count} and sum \eqref{eq:small} dyadically with
\(h_1=T^{-3/4}\) in place of \(h_0\). The bound per shell, up to
logarithms, is
\[
 T^{3/2} R^{-2}(1+RB)
   (1+RA+Y_0\sqrt{R h_1}+Y_0 A R h_1).
\]
Every power of \(R\) is nonpositive after expansion. At \(R=T^{-3/4}\)
this is \(O(T^3(1+T^{-3/4}Y_0))\), as required for \eqref{eq:transition}.

\subsection{Short gaps for triangular matrices}
\label{sec:short}

For \(b=g^{-1}\gamma g\) in the compact set and \eqref{eq:balanced}, all lower
entries of \(\gamma\) vanish by integrality. Remove diagonal signs
by an orthogonal multiplication on the left and write
\[
 N=\begin{pmatrix}1&u&w\\0&1&v\\0&0&1\end{pmatrix},\qquad
 S=b^t b=N^t N .
\]
Successive spacings of \(u,v,w\) are \(1/y_2,1/y_1,1/Y\)
with shifts, by direct multiplication. For the remaining \(R\gtrsim
T^{-1/2}\) we have \eqref{eq:kernel} with both frequency cutoffs. On every such shell
we have the additional count
\[
 \#\{r\asymp R,\ d\le h\}
 \lesssim (1+RB)(1+hA)(1+Y_0\sqrt{Rh}) .
 \tag{23}\label{eq:triangular}
\]
Indeed \(|u|,|v|,|w|\lesssim R\) by triangular factorization of
\(S=I+O(R)\). Interlace both the upper two-by-two compression of
\(N^tN\) and the lower two-by-two compression of \(NN^t\).
The matching extreme eigenvalues lie between the same two close
eigenvalues. The compression eigenvalues are
\(\exp(\pm2\operatorname{arsinh}(|u|/2))\) and the analogous pair
for \(|v|\). Consequently \(\bigl||u|-|v|\bigr|\lesssim h\). With \(u,v\)
fixed the trace argument in \eqref{eq:count} restricts \(w^2\) to two intervals
of length \(O(Rh)\). This proves \eqref{eq:triangular}.

Sum \eqref{eq:triangular} with the kernel weights from \(h_0=\sqrt{R/T}\) up to
\(h\lesssim T^{-3/8}\), including all smaller gaps in the first
interval. We have \(Y_0\sqrt{R h_0}\gtrsim T^{1/8}\).
The cost divided by \(T^{3/2}Y_0^2\) at scale \(h\) is at most
\[
 C (R+B^{-1})\big(\sqrt h+1/(A\sqrt h)\big)\lesssim T^{-1/8}.
\]
Indeed \(\sqrt h\lesssim T^{-3/16}\),
\(R/(A\sqrt h)\lesssim T^{1/4}R^{3/4}/A\lesssim T^{-1/8}\)
and \(1/(Y_0\sqrt h)\lesssim T^{-3/8}\).
This proves the short-gap contribution to \eqref{eq:transition}.

\subsection{From near stationarity to a set of frames}
\label{sec:frames}

It remains to count on shells \(r\asymp R,\ d\asymp h\),
\(T^{-3/8}\lesssim h\lesssim R\). In this subsection \(h\) denotes
a gap scale and \(x\) the integration variable of the correlation.
Up to \(O_N(T^{-N})\) for every fixed \(N\) we need only matrices for which,
at some point in the support of the two cutoffs,
\(|\nabla\psi(x)|\le 2 T^{5/8}\). Indeed above \(T^{5/8}\) repeated
integration by parts gains a power per step, since derivatives of
positive order of the phase are \(O_j(T)\), and a smooth cutoff at that
gradient threshold has derivative cost \(T^{3/8}\) per order, dominating
the cost \(T^{1/4}\) from \eqref{eq:cutoff}. There are polynomially many matrices.
For every retained matrix use the full correlation bound \eqref{eq:kernel}.

Let \(S=V\operatorname{diag}(z_i)V^t\) in decreasing eigenvalue order.
By \eqref{eq:commutator} in commutator form, \(\|[S,J(x)]\|\lesssim T^{-3/8}\).
The off-diagonal entries of \(J(x)\) in this eigenbasis are
\(O(T^{-3/8}/h)\). By the variational eigenvalue bound the diagonal
entries are within this error of a permutation of \(\tau\).
Thus \eqref{eq:cutoff} implies, for some permutation \(\pi\) and integer \(j\),
\[
 \left|(V\operatorname{diag}(\tau_{\pi(i)})V^t)_{13}
                     -2\pi jY/T\right|\lesssim \beta,\qquad
 \beta=T^{-1/4}+T^{-3/8}/h .
 \tag{24}\label{eq:frequency}
\]
Only \(O(J_0)\) frequencies occur. This deduction works even when
two spectral parameters agree.

Thicken each lattice triple by a sufficiently small constant times
the three respective mesh sizes. The rectangular cells for each
sign choice are disjoint in their interiors even with the shifts,
and have volume comparable to \(Y_0^{-2}\). Their diameters are
\(O(1/B)=O(T^{-3/8})\). By taking the constant small, the two gap
scales stay comparable throughout a cell, and the frame changes,
up to signs, by \(O(T^{-3/8}/h)\). Indeed expand a perturbed unit
eigenvector in the original basis and divide the residual by the
eigenvalue separations. Thus \eqref{eq:frequency} still holds with a larger constant.

The normalized Haar measure \(m\) of the union of allowed frames satisfies
\[
 m\lesssim_\varepsilon J_0\beta,\qquad m\le1 .
\]
To see this, fix a permutation \(\pi\) and write the entry in \eqref{eq:frequency}
as \(f(V)=\operatorname{tr}(D_0 V\Lambda V^t)\), where
\(D_0=(E_{13}+E_{31})/2\) and
\(\Lambda=\operatorname{diag}(\tau_{\pi(1)},\tau_{\pi(2)},\tau_{\pi(3)})\).
The three eigenvalues of \(D_0\) are \(1/2,0,-1/2\), with gaps at
least \(1/2\). For \(|\nabla f|\le q\) the commutator of \(D_0\)
with \(V\Lambda V^t\) is \(O(q)\), by rotation derivatives.
The spread of the normalized parameters is
\((t_1-t_3)/T=1-2/T\ge1/2\) for \(T\ge4\). At least one adjacent gap
is therefore at least \(1/4\), so one extreme eigenvalue of
\(\Lambda\) is separated from both others by at least \(1/4\),
even if the other two coincide.
In an eigenbasis of \(D_0\), the commutator bound forces the
off-diagonal entries of \(V\Lambda V^t\) to be \(O(q)\). For small
\(q\), diagonal approximation and the eigenvector equation thus put
the column of \(V\) for the isolated eigenvalue within \(O(q)\) of
a signed eigenvector of \(D_0\). This costs area \(O(q^2)\). All derivatives of \(f\)
are bounded uniformly in the parameters. For \(|\xi|\ge1\), decompose at gradient
\(|\xi|^{-1/2}\) and dyadically above. Three integrations by parts
on scale \(q\) cost \(O(q^2(|\xi|q^2)^{-3})\), as in Section~\ref{sec:correlation}.
Consequently \(|\int_K e^{i\xi f(V)}dV|\lesssim(1+|\xi|)^{-1}\).
Majorizing an interval of radius \(C\beta\) by a translated scaled
smooth bump and Fourier inverting gives \(O(\beta\log(2/\beta))\)
for \(\beta\le1\). Larger intervals are trivial. Take the union over
the frequencies and six permutations.

\subsection{Volume of the inverse image in triangular coordinates}
\label{sec:volume}

\begin{lemma}[Volume in triangular coordinates]
Let \(\mathcal{E}\) be a measurable set of frames of Haar measure \(m\),
invariant under eigenvector signs. For \(r\asymp R,\ d\asymp h\), the
volume of the triples mapping to these frames satisfies
\[
 \operatorname{vol}\{(u,v,w):r\asymp R,\ d\asymp h,\ V\in\mathcal{E}\}
              \lesssim R h^{3/2} m^{1/2}.
 \tag{25}\label{eq:volume}
\]
All radii are below a sufficiently small absolute constant, as allowed
in \eqref{eq:multiplier}.
\end{lemma}

\begin{proof}
We include the multiplicity in the change of variables.

Use the singular-value decomposition
\(N=U\operatorname{diag}(\sqrt{z_i})V^t\). Write \(C=(U_{ij}^2)\)
for the matrix of entrywise squares. The absolute Jacobian for
\((u,v,w)\mapsto V\) relative to rotation measure is comparable to
\[
 \frac{|\det C|}{R^2 h}
 \asymp\frac{|P(u,v,w)|}{R^4h^2},\qquad
 P=\det\big[\,\mathbf{1},\operatorname{diag}(NN^t),
                          \operatorname{diag}((NN^t)^{-1})\,\big].
\]
Inside this determinant the diagonals are column vectors. The second
comparison follows by multiplying \(C\) by the matrix with rows
\((1,z_i,z_i^{-1})\), of absolute determinant
\(\prod_{i<j}|z_i-z_j|\asymp R^2 h\), since \(\prod z_i=1\).

For the first comparison work on positive symmetric determinant-one
matrices \(S\) near \(I\). Use the three upper entries of the positive
upper triangular factor in \(S=N^tN\), together with
\(p=\log S_{11}, q=\log(S^{-1})_{33}\). These are smooth coordinates
with bounded density in both directions by triangular factorization,
since \(p,q\) determine the first and last diagonal entries and the
determinant fixes the other. The required slice is \(p=q=0\).
In eigen-coordinates \((\log z_1,\log z_2,V)\) the volume density is
comparable to \(R^2h\), because the three infinitesimal rotations
multiply the respective off-diagonal entries by eigenvalue differences.
At fixed \(V\) the two differentials of \(p,q\) on the slice are
\(\sum_i U_{1i}^2 d\log z_i,-\sum_i U_{3i}^2 d\log z_i\).
Indeed \(U_{1i}=\sqrt{z_i}V_{1i}\) from the first row of \(N^tU\),
and \(U_{3i}=V_{3i}/\sqrt{z_i}\) from the last row of \(NV\).
Using \(\sum d\log z_i=0\) and the column sums of \(C\), the
two-by-two determinant has modulus \(|\det C|\).
Taking the ratio of the full Jacobians for \((p,q,V)\) and
\((p,q,u,v,w)\) gives the asserted slice Jacobian.

Where this Jacobian is nonzero the multiplicity for a given \(V\)
is bounded absolutely. The eigenvalues solve
\[
 \sum V_{1i}^2 z_i=1,\qquad
 \sum_i V_{3i}^2 \prod_{j\ne i} z_j=1,\qquad z_1z_2z_3=1 .
\]
The first is a plane. On it the other two equations are a conic
and a cubic, transverse at each point under consideration by the
nonzero two-by-two determinant. There are at most six such points.
Indeed linear components give at most three per line unless the line
is shared, in which case there is no transverse intersection on it.
For a nonsingular conic with a real point, intersect lines through
that point with the conic. The second intersection in homogeneous
coordinates is quadratic in the two direction parameters, by canceling
the known linear factor. This parametrizes the conic including the
base point by its tangent. Substitution into the homogenized cubic
gives a binary form of degree six, or vanishes identically, in which
case there are no transverse points. Singular points themselves
cannot be transverse. The triangular factor is unique for fixed \(S\).
Thus ordinary change of variables on injective patches, partitioned
into disjoint measurable pieces, counts with bounded multiplicity.

It remains to control the small Jacobian region. Direct expansion gives
\[
 \begin{aligned}
 P&=v^2\big(v^2+(uv-w)^2\big)
        -(u^2+w^2)\big(v^2+(uv-w)^2-u^2\big)\\
  &=u^4-u^2v^2+v^4-w^4+O(R^5).
 \end{aligned}
\]
The derivative in \(w\) of the error is \(O(R^4)\). Also
\(\max(|u|,|v|,|w|)\asymp R\) by triangular factorization and
\(S-I=O(\max(|u|,|v|,|w|))\) with norm comparable to \(R\).
In fact, writing \(t_*=\max(|u|,|v|,|w|)\), the error is
\((2uvw-u^2v^2)(u^2+w^2-v^2)\), bounded by \(9t_*^5\) with
\(w\)-derivative at most \(12t_*^4\) in modulus for \(t_*\le1\).
Thus on \(|P|\le\alpha R^4\), for small fixed upper bounds on
\(\alpha,R\), one has \(|w|\gtrsim R\), since
\(u^4-u^2v^2+v^4\ge (u^4+v^4)/2\). There
\(|\partial_wP|\gtrsim R^3\) with fixed sign on each side of zero
in that range. The \(w\)-length is \(O(\alpha R)\) for each \(u,v\).
The same bound for larger \(\alpha\) follows from the full length.
The interlacing argument of Section~\ref{sec:short} gives
\(\bigl||u|-|v|\bigr|\lesssim h\). The small Jacobian volume is therefore at
most \(C\alpha R^2 h\). On its complement the change of variables
bounds the volume by \(C h^2 m/\alpha\). Balancing the two by
\(\alpha=\sqrt{hm}/R\) proves \eqref{eq:volume}, with the zero case by a limit.
\end{proof}

\subsection{Summation}
\label{sec:summation}

The thickened cells and \eqref{eq:volume} bound the count by
\(C Y_0^2 R h^{3/2} m^{1/2}\). The individual kernel bound \eqref{eq:kernel} is
\(O(T^{3/2}R^{-1/2}/h)\). Hence the shell cost is at most
\[
 C T^{3/2}Y_0^2 (R h m)^{1/2}
 \lesssim_\varepsilon T^{11/8}Y_0^2 J_0^{1/2},
\]
because \(h\beta=hT^{-1/4}+T^{-3/8}\lesssim T^{-1/4}\).
Summing, adjoining the short gaps and small displacements, and using
the input mass in Cauchy--Schwarz proves \eqref{eq:transition}.

Integrate \eqref{eq:transition} against \(|\phi|^2\) in the box. By \eqref{eq:mass} the resulting
\(M^2\) is \(\lesssim_\varepsilon T^{1+\nu}/(A Y_0)\). We obtain
\[
 L^4\lesssim_\varepsilon
 \frac{T^{4+\nu}}{A Y_0}
 +\frac{T^{13/4+\nu}}{A}
 + T^{19/8+\nu}B (1+T/Y_0)^{1/2}
 \lesssim T^{23/8+3\nu/2}.
 \tag{26}\label{eq:summation}
\]
Indeed \(A Y_0\ge T^{9/8}\), \(A\ge T^{3/8}\), and
\(B^2(1+T/Y_0)\le Y_0+T\). This completes the transition.

\section{A local estimate in the two logarithmic heights}
\label{sec:heights}

We need a bound for the abelian Fourier coefficients in the cusp.
The problem reduces to a two-dimensional semiclassical estimate.
For the general theory of such estimates, see Koch, Tataru and
Zworski~\cite{KTZ}. We give the uniform local argument here.

\begin{proposition}[Logarithmic heights]
For a unit-size rectangle \(Q\) in the \(s\)-plane let \(Q^+\)
be a fixed slightly larger rectangle. Suppose \(f=C_{m,n}/Y\)
and \(m,n\ne0\). Then
\[
 \|f\|_{L^4(Q,ds)}^4
       \lesssim_\varepsilon T^{2/3}\|f\|_{L^2(Q^+,ds)}^4 .
 \tag{27}\label{eq:local-height}
\]
\end{proposition}
Here and in the rest of the proof the loss permitted by
\(\lesssim_\varepsilon\) is as specified above. A bound with any
fixed exponent below \(7/8\) would suffice.

By \eqref{eq:laplacian}, translating and making a fixed linear change of variables,
we have in the new coordinates \(x\in\mathbb R^2\)
\[
 \begin{gathered}
 H f=0,\qquad H=-h^2\Delta+V-1,\qquad
 h=(\lambda-1)^{-1/2}\asymp T^{-1},\\
 V=c_1 e^{\ell_1(x)}+c_2 e^{\ell_2(x)}
 \end{gathered}
\]
where \(c_i\ge0\) and the two real linear forms are fixed and
independent. Here \(\Delta\) is the Euclidean sum of second
derivatives. If the coefficients are large enough that \(V\ge2\)
throughout the enlarged patch, testing against \(\chi^2\bar f\)
gives exactly
\[
 h^2\|\nabla(\chi f)\|_2^2+\int (V-1)|\chi f|^2
       =h^2\int |\nabla\chi|^2|f|^2 .
\]
Nested cutoffs give arbitrary powers of \(h\) on the inner patch.
For the \(L^4\) passage use
\(\|v\|_4^2\lesssim\|v\|_2\|\nabla v\|_2\), which follows by bounding
\(|v|^2\) along each of two coordinate lines by the integral of
\(2|v\partial_i v|\), multiplying and integrating.
Otherwise the coefficients and all local derivatives are bounded.
Also \(|\nabla V|\gtrsim V\) by independence.

Extend \(V\) smoothly with compact support, unchanged on an intermediate
patch, and normalize the outer \(L^2\) norm to one. For \(g=\chi f\)
with a cutoff inside that patch, equal to one on a neighborhood of
the desired output, the same energy identity and the commutator give
\(\|g\|_2+h^{-1}\|Hg\|_2\lesssim1\). Take a real smooth compact
frequency cutoff \(P=p(hD_x)\), equal to one on \(|\xi|\le C\) for
a large fixed \(C\). The commutator of \(V\) with \(P\) has norm
\(O(h)\) by its convolution kernel and the mean-value inequality.
Thus \(v=(1-P)g\) satisfies \(\|Hv\|_2\lesssim h\). Positivity on
this frequency range, by the Fourier transform and boundedness of
\(V-1\), gives \(\|v\|_2+h\|\nabla v\|_2\lesssim h\).
The displayed two-dimensional inequality gives \(\|v\|_4=O(h^{1/2})\).

\subsection{A short-time operator bound}
\label{sec:time}

Let \(U(t)=\exp(-itH/h)\) and let \(\chi_0\) be an output cutoff equal
to one on the desired patch and supported where \(V\) is unchanged.
The unitary evolution here can be obtained by iterating Duhamel's
formula with the free Fourier multiplier and bounded real potential.
For each fixed \(h\) the series converges on bounded time intervals by
the factorial bound on iterated time integrals, also on smooth Sobolev
data. Differentiation gives conservation of squared norm, and uniqueness
gives the group law. We claim, for small fixed \(a>0\), that
\[
 \left\|\chi_0 P\int_0^a b(t)U(t)\,dt\right\|_{2\to4}
       \lesssim h^{-1/6}(1+|\log h|)^{1/2}
 \tag{28}\label{eq:time}
\]
for bounded piecewise smooth weights with bounded total variation,
extended by zero. This proves \eqref{eq:local-height}, since averaging
\(g=U(t)g+i\int_0^t U(s)(Hg/h)\,ds\) gives two such operators
with input norms \(O(1)\).

Multiply the operator in \eqref{eq:time} by its adjoint. Its time weight
\(w(\tau)=\int b(s+\tau)\overline{b(s)}\,ds\) is bounded and
Lipschitz, by the translation inequality for functions of bounded
variation. A dyadic interval \(|\tau|\asymp l\), of either sign,
has \(L^2\)-operator bound \(O(l)\) by unitarity. We show that
the integral on it, with kernel \(\chi_0 P U(\tau)P\overline{\chi_0}\),
has \(L^1\)-to-\(L^\infty\) bound
\[
 C h^{-1}\min(1,h^{1/3}/l)\quad (h\le l\le a).
 \tag{29}\label{eq:dispersive}
\]
On \(|\tau|\le h\) use \(O(h^{-1})\) after integration by
\(\|P\|_{2\to\infty}=O(h^{-1})\). Interpolation halfway between
the two bounds gives \(O(h^{-1/3})\) from \(4/3\) to 4 per interval.
For clarity, the interpolation here follows by pairing the operator
against two simple functions of unit \(L^{4/3}\) norm, raising their
moduli to \((4/3)(1-z/2)\) with phases kept fixed and applying the
three-lines inequality on \(0\le\Re z\le1\) at \(1/2\).
The boundary norms are \(L^1,L^2\) respectively. The three-lines
inequality follows from the maximum principle after dividing by the
geometrically interpolated constants and inserting \(e^{\delta z^2}\),
then sending \(\delta\) to zero. Summation and duality prove \eqref{eq:time}.

\subsection{Verification of the time kernel estimate}
\label{sec:parametrix}

We include the short-time construction for \eqref{eq:dispersive}. It suffices to consider
\(U(t)P\) before the left \(P\). For \(|t|\le 2a\) its kernel is given,
up to a remainder specified below, by
\[
 (2\pi h)^{-2}\int
 e^{i(S(t,x,\xi)-y\cdot\xi)/h}
 \sum_{j=0}^5 h^j a_j(t,x,\xi)\,d\xi .
 \tag{30}\label{eq:parametrix}
\]
The real phase solves
\(S_t+|\nabla_x S|^2+V-1=0,\ S(0,x,\xi)=x\cdot\xi\).
To construct it start with momentum \(\xi\) and variable starting
position \(z\), and solve
\(\dot X=2\Xi,\ \dot\Xi=-\nabla V(X)\).
For bounded \(\xi\), \(X(t)=z+2t\xi+O(t^2)\) with the same estimate
on derivatives of the remainder. The map from \(z\) to \(X(t)\)
is invertible by contraction for small \(a\). Add to \(z\cdot\xi\)
the integral of \(|\dot X|^2/4+1-V(X)\) along the path to \(x\).
First variation, integrating the velocity term by parts, gives
\(S_x=\Xi(t)\), \(S_\xi=z\) and the stated time equation. All
derivatives needed on compact frequency ranges are bounded except
for the initial linear term in \(x\). In particular
\(S_{\xi\xi}=-2tI+O(t^2)\).

For \(\mathcal{D}=\partial_t+2\nabla S\cdot\nabla+\Delta S\), take
\(\mathcal{D}a_0=0,\ a_0(0)=p(\xi)\) and
\(\mathcal{D}a_j=i\Delta a_{j-1},\ a_j(0)=0\) for \(1\le j\le5\).
Integration along the same paths gives uniformly smooth amplitudes
supported in the original frequency support. Substitution shows the
error of \(ih\partial_t-H\) has amplitude \(h^7\Delta a_5\).
It is compactly supported in \(x\), since away from the fixed enlarged
support of \(V\) the paths are free and \(a_0=p,\ a_{j>0}=0\).
At each fixed \(y\) its \(L^2_x\) norm is \(O(h^5)\) even by absolute
values. The initial kernel is exactly that of \(P\). Duhamel and
unitarity give remainder \(O(h^4)\) in \(L^2_x\) per column, hence
\(O(h^3)\) pointwise after the left \(P\). The left convolution by
\(P\) has bounded \(L^1\) kernel norm and arbitrary power decay at
fixed nonzero distances, by Fourier integration by parts. Thus for
\eqref{eq:parametrix} it is enough to work with \(x\) in a fixed small neighborhood
of the support of \(\chi_0\) where the exponential formula for \(V\)
holds.

Put \(d=|x-y|\). If \(d>C_1 l\) for a large fixed \(C_1\), integrate
by parts in \(\xi\) using \(|S_\xi-y|\gtrsim d\). The integrated
bound is \(O_N(l h^{-2}(h/l)^N)\), sufficient for \eqref{eq:dispersive}. If
\(d\le C_1 l\) there is a unique critical \(\xi\) in a larger fixed
ball, by \(S_\xi=x-2t\xi+O(t^2)\) and contraction, with the phase
constructed on that larger ball. Enlarge the ball first and decrease
\(a\) as necessary. The stationary momentum may be outside the
amplitude support. For \(|t|\asymp l\) the result of the \(\xi\)
integral including its prefactor is
\[
 (h l)^{-1} e^{i\mathcal{A}(t,x,y)/h} c(t,x,y;h)+O(l^{-2}),
 \qquad |c|+l|\partial_t c|\lesssim1 .
 \tag{31}\label{eq:stationary}
\]
Here the bounds are uniform on each time interval of either sign.
Indeed, after division of the phase by \(l\), its \(\xi\)-Hessian
is \(-2(t/l)I+O(l)\), uniformly definite with sign opposite to \(t\).
Differentiating the critical point equation shows that
\(l\partial_t\xi_{\mathrm{crit}}=O(1)\) for fixed \(x,y\).
Taylor's formula about the critical point followed by the positive
square root of the averaged signed Hessian gives a smooth local
change to a signed quadratic form with bounded derivatives, including
one \(l\partial_t\) derivative. Outside a small fixed neighborhood
integrate twice by parts.
For the quadratic integral use Fourier inversion of the new amplitude
and the damped Gaussian integral. Replacing the resulting multiplier
\(\exp(\pm i h|\zeta|^2/(2l))\) by \(1\) costs \(O(h/l)\) relative
to the factor \(O(h/l)\), since the Fourier amplitude has bounded
second absolute moment. Including the prefactor, the absolute error
is \(O(h^{-2}(h/l)^2)=O(l^{-2})\), also when the leading term vanishes.
Only the leading amplitude requires a time derivative in \eqref{eq:stationary}.
The integrated error \(O(1/l)\) is admissible in \eqref{eq:dispersive}.

The critical action \(\mathcal{A}\) is the action from \(y\) to \(x\).
For the straight segment \(Z(s)=y+s(x-y)\), \(0\le s\le1\), write
the path as \(Z+t^2 W\). Then
\[
 W''=-2\nabla V(Z+t^2 W),\qquad W(0)=W(1)=0 .
\]
The inverse second derivative with zero endpoints has a bounded
integral kernel, so contraction and differentiation give smooth
dependence on \(t^2,x,y\) with bounded derivatives. Substitution yields
\[
 \mathcal{A}=\frac{d^2}{4t}
   +t\left(1-\int_0^1 V(Z)\,ds\right)+t^3 C(t^2,x,y),\qquad
 C(0,x,x)=-|\nabla V(x)|^2/12 .
\]
For the last identity \(W=s(1-s)\nabla V(x)\) at \(t=0,y=x\),
and the cubic coefficient is the integral of
\(|W'|^2/4-\nabla V(x)\cdot W\).

If \(V(x)\ge1/2\), then \(|\nabla V(x)|\gtrsim1\).
For sufficiently small \(a\) the third derivative is negative
and bounded away from zero, since it is
\(-3d^2/(2t^4)-|\nabla V(x)|^2/2+O(d+t^2)\).
If \(V(x)<1/2\) and \(d\le \eta l\) for a sufficiently small fixed
\(\eta>0\), the first derivative is bounded away from zero and the
second is \(O(1/l)\). One integration by parts on an interval of
length \(O(l)\) then costs \(O(h)\). Otherwise in this latter
potential range the second derivative has magnitude \(\gtrsim 1/l\),
by the leading \(d^2/(2t^3)\) term. The second or third derivative
test, together with the trivial length bound, therefore bounds the
time integral of \(e^{i\mathcal{A}/h}cw\) by \(O(\min(l,h^{1/3}))\).

The derivative tests use the fact that \(cw\) has bounded supremum and total
variation on each interval by \eqref{eq:stationary} and the Lipschitz bound for \(w\).
If \(|\partial_t^2\mathcal{A}|\ge b>0\), the first derivative is
monotone. The interval where \(|\partial_t\mathcal{A}|\le\sqrt{bh}\)
has length at most \(2\sqrt{h/b}\). Integrating by parts on each
of the at most two complementary intervals costs \(O(\sqrt{h/b})\)
by monotonicity of the reciprocal first derivative there. In
particular \(b\gtrsim1/l\) gives \(O(\sqrt{hl})\), which is
\(O(h^{1/3})\) since \(h\le l\le a\le1\).
If \(|\partial_t^3\mathcal{A}|\gtrsim1\), the second derivative is
monotone and the interval where
\(|\partial_t^2\mathcal{A}|\le h^{1/3}\) has length \(O(h^{1/3})\).
Applying the second derivative test with \(b=h^{1/3}\) on its
complement gives \(O(h^{1/3})\) as well. Multiplying the time
bound by \((hl)^{-1}\) and including the integrated error proves
\eqref{eq:dispersive}, hence \eqref{eq:time} and \eqref{eq:local-height}.

\section{Completing the fourth moment}
\label{sec:completion}

\begin{proof}[Proof of the theorem]
Use the box argument for \(Y_0\lesssim T^{1+\nu}\), with boxes
on a fixed multiplicative boundary assigned to that range. For
\(Y_0>T^{1+\nu}\) in the remaining boxes, all nonzero central
frequencies are negligible by Section~\ref{sec:coordinates}, since their scaled length
is at least a constant times \(Y_0\). Use a smaller exponent, say
\(\nu/2\), in the frequency cutoff here. The remaining Fourier
polynomial in \(x_1,x_2\) has at most
\(N\lesssim T^{2+2\nu}/Y_0\) terms, from
\(|m|y_1, |n|y_2\lesssim T^{1+\nu}\) and the nonzero simple indices.
The cutoff can be made rectangular and constant on the box by
taking the upper bounds over its heights. On the torus,
Cauchy--Schwarz and Parseval give a fourth moment at most
\(N(\sum |C_{m,n}|^2)^2\), also for complex coefficients.
In logarithmic heights, substituting \(C=Y B\), this gives
\[
 \begin{aligned}
 \int_{\mathrm{box}}|\phi|^4
 &\lesssim N Y_0^2
   \left(\sum_{m,n}\|B_{m,n}\|_{L^4(Q)}^2\right)^2
       +O_J(T^{-J})\\
 &\lesssim_\varepsilon N Y_0^2 T^{2/3}
   \left(\sum_{m,n}\|B_{m,n}\|_{L^2(Q^+)}^2\right)^2
       +O_J(T^{-J})\\
 &\lesssim_\varepsilon T^{8/3+2\nu}.
 \end{aligned}
\]
The first line uses the triangle inequality in \(L^2(ds)\) for the
sum of squares. The next two use \eqref{eq:local-height} and \eqref{eq:prime} with \(Z\asymp Y_0\).
Here \(Q^+\) only changes height constants. This is where integrating
the Haar density over the two heights matters in the deep cusp.

Beyond the individual height cutoffs the total error is negligible
by Section~\ref{sec:coordinates}. There are \(O((1+\log T)^2)\) remaining boxes. Combine
the last estimate with \eqref{eq:bulk} and \eqref{eq:summation}, taking \(\nu>0\) and the other
losses sufficiently small in terms of the desired \(\varepsilon\).
This proves \eqref{eq:moment}. Taking a fourth root and changing from \(T\) to
the Laplace eigenvalue divides the exponent by eight, giving \eqref{eq:norm}.
More explicitly, \(T^{23/32+\varepsilon/4}\asymp
(1+\lambda_\phi)^{23/64+\varepsilon/8}\), and the loss can be renamed.
\end{proof}

\appendix
\section{Residual losses in the fourth moment}
\label{sec:losses}

Let \(T\asymp(1+\lambda_\phi)^{1/2}\), let \(A\ge B\) be the dyadic
simple-root heights, and put \(Y_0=AB\). Write \(M\) for the integral
of \(|\phi|^2\) on a fixed enlargement of the box. In this appendix
we suppress constants, logarithms and arbitrarily small exponent losses.

Improving on \(13/32\) in the norm requires a fourth-moment exponent
strictly below \(13/4\) in \(T\). The bound \eqref{eq:moment} gives
\(23/8\), hence \(23/64+\varepsilon\) in the norm with respect to the
Laplace eigenvalue. Choosing the loss below \(1/1600\) gives the
fixed exponent \(9/25=13/32-37/800\).

\subsection{The cost of direct interpolation}

At \(A=B=T^{1/2}\) the geometric pointwise estimate
\[
 |\phi|^2\lesssim T^3+T^2Y_0+T^{3/2}Y_0^2
\]
allows \(T^{7/2}\). Even with the squared-mass bound
\(M\lesssim (T/(A Y_0))^{1/2}=T^{-1/4}\) from prime rescaling,
using the pointwise estimate once against \(|\phi|^2\) leaves
\(T^{13/4}\). Using volume alone would allow \(T^7Y_0^{-2}=T^5\)
in this box. The coordinate volume is the integral over a unit
unipotent cube times a height rectangle. Only bounded overlap is
available on the quotient.

Using the squared mass again on the input of the compact kernel
saves a further factor of \(T^{1/4}\) in this example. In a compact
box \(M\) can still be of constant order, so it is essential to
control the large diagonal kernel over its small support. The test
against \(|\phi|^2\phi\) in Section~\ref{sec:local} does this before estimating
the far part. The central translation argument then lowers the
remaining transition estimate.

\subsection{Bounds by region}

The last column gives the largest exponent of \(T\) in the fourth
moment as \(\nu\downarrow0\). Height cutoffs allow fixed factors.
In the last row \(\nu>0\) is fixed and \(J\) is arbitrary.

\begin{center}
\small
\renewcommand{\arraystretch}{1.32}
\setlength{\tabcolsep}{3pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Region or contribution & Fourth moment bound & Exponent in \(T\)\\
\midrule
\(Y_0\le T,\ B\le T^{3/8}\)
 & \(T^{11/4}+T^{5/2}B\) & \(23/8\)\\
\(Y_0\le T,\ B\ge T^{3/8},\ r\le T^{-1/2}\)
 & \(T^4/(A Y_0)+T^{13/4}/A\) & \(23/8\)\\
\(Y_0\le T,\ B\ge T^{3/8},\ r>T^{-1/2}\)
 & \(T^{19/8}B(1+T/Y_0)^{1/2}\) & \(23/8\)\\
\(Y_0>T^{1+\nu}\), abelian modes
 & \(T^{8/3+2\nu}\) & \(8/3\)\\
One height above \(T^{1+\nu}\)
 & \(O_J(T^{-J})\) & Arbitrary decay\\
\bottomrule
\end{tabular*}
\end{center}

The bounds \eqref{eq:bulk} and \eqref{eq:summation} extend the geometric range to
\(Y_0\lesssim T^{1+\nu}\) with losses of \(T^\nu\) and \(T^{3\nu/2}\),
respectively. The Fourier estimate begins at that boundary.

\subsection{Two sources of the exponent 23/8}

\begin{enumerate}
\item At \(A=B=T^{3/8}\), the bound on \(M^2\) is \(T^{-1/8}\).
   Both the \(T^{3/2}Y_0^2\) term of \eqref{eq:local} and the \(T^3\) term of \eqref{eq:transition}
   cost \(T^3\) before that factor. The spacing of the allowed central
   frequencies in \eqref{eq:cutoff} is of order \(T^{-1/4}\), the width used there.
   The union of intervals can therefore occupy a proportion of
   constant order at this endpoint. Narrowing the intervals raises the derivative cost in \eqref{eq:small}.
\item For \(A=B\) between \(T^{3/8}\) and \(T^{1/2}\),
   \(B\sqrt{T/Y_0}=T^{1/2}\). Thus the last term of \eqref{eq:summation} still
   allows \(T^{23/8}\) along a continuum of scales. In \eqref{eq:volume} the
   determinant can vanish. A uniform bound on the inverse Jacobian
   would therefore be unjustified. The proof balances the volume of
   the small-determinant region against the bound from changing
   variables on its complement.
\end{enumerate}

These are limitations of the estimates. They give no matching lower
bounds for automorphic forms. Even a stronger transition bound would
leave positive powers in the compact and deep cusp estimates.

\subsection{Spectral interpretation}

With \(F=|\phi|^2\) and \(V=\operatorname{vol}(X)\), Hilbert space
orthogonality gives
\[
 \|F\|_2^2=V^{-1}+\|F-V^{-1}\|_2^2 .
\]
A spectral resolution of the last term must include the continuous
spectrum. Positivity by itself supplies no small upper bound on
that term. The proof uses Fourier Parseval on the unipotent fibers
and an adjoint-kernel calculation, and assumes no triple-product
identity or unproved moment estimate. It leaves
\(\|\phi\|_4\ll_\varepsilon(1+\lambda_\phi)^\varepsilon\) unresolved.

\subsection{Scope of the finite checks}

The accompanying program \texttt{verify.py} uses exact arithmetic to
check the rational margins, coordinate and cutoff identities, and
determinant expansion. On each of the relevant polyhedra a maximum
of affine functions minus an affine bound is convex. Checking all
vertices therefore verifies the exponent inequalities on the whole
region. These calculations do not establish the analytic estimates
or their uniformity. In particular, the strip enlargement in \eqref{eq:strip}--\eqref{eq:mass},
the frequency cutoff inside the periodized sum in \eqref{eq:cutoff}, the frame
Jacobian and multiplicity in \eqref{eq:volume}, and the oscillatory integral
bound \eqref{eq:dispersive} require independent mathematical review.

\section*{Author Contributions}

Peiwei Wu and Qian Peng conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}